\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers XLVIII}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ee}{\mathrm e}

\newcommand{\Prb}{\mathbb P}

\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the forty-eighth paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\Law}{\mathcal L}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\bad}{\mathcal P}
\newcommand{\T}{\mathbb T}
\newcommand{\id}{1_G}
\title[Uniform decoupling of gauge orbits]{Uniform decoupling of complete gauge orbits on four-dimensional tori}
\hypersetup{pdftitle={Uniform decoupling of complete gauge orbits on four-dimensional tori}}
\begin{document}
\begin{abstract}
We prove a uniform spatial mixing bound for a finite gauge group on the four-dimensional discrete torus at weak coupling. The plaquette energy is invariant under conjugation and inversion and has a unique minimum at the identity. The total variation distance between the joint law of the complete local gauge orbits in a box of radius $R$ and outside the box of radius $3R$, and the product of their laws, is at most $CR^4\exp(-ctR^{1/6})$. The estimate holds for dyadic side length $N\ge16R$ and sufficiently large $R$ and inverse coupling $t$. It is independent of the exterior volume. We prove the same bound for the full edge restrictions by an identity of total variation distances.
\end{abstract}
\maketitle

\section{Large regions at weak coupling}
Consider two loops based at the same vertex with transports $g,h$ in
$G=\mathrm{SL}_2(\F_3)$. A change of gauge at the base vertex conjugates both
transports by the same matrix. Write $[g]$ for the conjugacy class of $g$.
The $24^2=576$ ordered pairs give the following counts.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Data retained for $(g,h)$ & Distinct records\\
\midrule
The two matrices in order & 576\\
The classes $[g],[h],[gh]$ & 75\\
The classes $[w(g,h)]$ for every word $w$ & 75\\
The full orbit under simultaneous conjugation & 76\\
\bottomrule
\end{tabular}
\end{center}
The two orbits that the word classes merge are represented by
$(I,J)$ and $(J,I)$, where
\[
 I=\begin{pmatrix}0&1\\2&0\end{pmatrix},\qquad
 J=\begin{pmatrix}1&1\\1&2\end{pmatrix}.
\]
For every word $w$, the elements $w(I,J)$ and $w(J,I)$ are conjugate.
No single matrix in $G$ exchanges $I$ and $J$ by conjugation.
Section~\ref{example} explains the lost orientation, and
Section~\ref{finite} verifies the counts.

We compare the complete information in two separated regions of a periodic
lattice. A single exchange of two samples controls their joint law even when
the outer region contains every edge beyond the separating layer.

Let $\T_N=(\Z/N\Z)^4$, with the periodic maximum distance. Fix one orientation for each nearest-neighbor edge, and give it a value $U_{xy}$ in a finite group $G$. Set $U_{yx}=U_{xy}^{-1}$. For each elementary square $p$ write $H_p(U)$ for the ordered product around its boundary. Choose the same function $E:G\to[0,\infty)$ for every square, with
\begin{equation}\label{energy}
 E(\id)=0,\quad E(g)\ge\delta>0\ \ (g\ne\id),\qquad
 E(hgh^{-1})=E(g^{-1})=E(g).
\end{equation}
Thus the energy is independent of the initial vertex and the orientation of the boundary. Use the probability law
\[
 \mu_t(U)=Z_t^{-1}\exp\left(-t\sum_p E(H_p(U))\right)
\]
with counting measure, each unoriented square counted once. A vertex gauge $g$ acts by $U_{xy}\mapsto g_x U_{xy}g_y^{-1}$.

For an edge set $A$ denote by $U_A$ the restriction and by $\pi_A(U)$ its orbit under all gauges at the incident vertices. This convention applies separately to each connected component and imposes no boundary framing. In a connected component a spanning tree can be set to the identity, leaving a tuple of based transports modulo simultaneous conjugation. We use $\TV(\nu,\nu')=\frac12\sum|\nu-\nu'|$. For finite random variables define
\[
 \Delta(Y,Z)=\TV(\Law(Y,Z),\Law(Y)\otimes\Law(Z)).
\]

\begin{thm}\label{main}
There are positive constants $c,C,t_0,R_0$ depending only on $|G|$ and $\delta$ with the following property. Suppose $N$ is a power of two, $R$ is an integer, $N\ge16R$, $R\ge R_0$ and $t\ge t_0$. Let $D_r$ be the closed vertex box of radius $r$ about any fixed vertex. Let both endpoints of each edge of $A$ be in $D_R$, and both endpoints of each edge of $B$ be outside $D_{3R}$. Then
\begin{equation}\label{bound}
 \Delta(U_A,U_B)=\Delta(\pi_A(U),\pi_B(U))
 \le CR^4\exp(-ctR^{1/6}).
\end{equation}
\end{thm}

The exterior may contain winding cycles. In particular the theorem allows all the edges of the two indicated regions. For bounded complex observables of the two restrictions it gives a covariance bound of twice the right hand side times the two sup norms. Edges of a path joining the two regions are outside the scope of this two-region estimate.

\subsection{Quantitative comparison with Adhikari and Cao}\label{comparison}
For the character $\chi$ of a unitary representation take
$E_\chi(g)=\operatorname{Re}(\chi(1_G)-\chi(g))$ and assume
$\Delta_G=\min_{g\ne1_G} E_\chi(g)>0$.
Adhikari and Cao \cite[Theorem 1.1]{AC} work in a four-dimensional lattice
box with free boundary. Let $B_1,B_2$ be axis-parallel rectangles at
vertex distance at least $L$ in the maximum norm. Write $|B_i|$ for the
number of unoriented plaquettes in $B_i$. In each rectangle let $F_i$ be
a function of finitely many loop transports, invariant under conjugation
of each argument separately. For $\|F_i\|_\infty\le1$ and
$\beta\ge(114+4\log|G|)/\Delta_G$, their bound is
\begin{equation}\label{ACbound}
 |\operatorname{Cov}(F_1,F_2)|\le
 4\bigl(4\cdot10^{24}|G|^2\bigr)^{|B_1|+|B_2|}
 \exp\bigl(-\tfrac12\beta\Delta_G(L-1)\bigr).
\end{equation}
Their Proposition~3.3 supplies a common exchange for this class of observables.

To compare the size dependence, take $B_1=D_R$ and $B_2=5Re_1+D_R$
with $D_R$ centered at the origin. In a box containing both rectangles
and on the torus with $N\ge16R$, their distance is $L=3R$.
Each of the six pairs of coordinate directions contributes $(2R)^2(2R+1)^2$
plaquettes per box. Hence
\[
 |B_1|+|B_2|=12(2R)^2(2R+1)^2.
\]
Fix $t=\beta$ above both thresholds and use $E_\chi$ in both models.
The logarithm of the right side of \eqref{ACbound} grows as
$\Theta(R^4)$ for these boxes. On the torus, $B_2$ lies outside $D_{3R}$,
so \eqref{bound} gives
\[
 |\operatorname{Cov}(F_1,F_2)|\le
 2CR^4\exp(-ctR^{1/6})\longrightarrow0 .
\]
This compares upper bounds under their respective boundary conditions.
For fixed rectangles \eqref{ACbound} gives the faster exponential decay
in distance. The estimate \eqref{bound} allows growing regions and also
covers every exterior edge at once, with no exterior volume factor.

We use the two-sample exchange principle of \cite{AC}. A multiscale construction locates sets of edges where the exchange must be made as a unit. A chessboard estimate, in the spirit of \cite{Biskup}, bounds the probability of a large surviving cluster. Reflections through sites suffice for the particular events used here. This lets us work with \eqref{energy} without a character expansion. We use local flat extensions to choose gauges, keeping all noncontractible parts of the torus outside the gauge construction.

\subsection{The model from the Complex Geometry of Integers}\label{example}
The motivating example has $G=\mathrm{SL}_2(\F_3)$ and the following energy as a function of element order, for $0.49\le q\le0.50$.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Order & 1 & 2 & 3 & 4 & 6\\
Number of elements & 1 & 1 & 8 & 6 & 8\\
$E_q$ & 0 & $8q$ & 6 & $4+4q$ & $6+2q$\\
\bottomrule
\end{tabular}
\end{center}
Here $\delta=3.92$ works uniformly. The orbit estimate uses only the uniform gap and the symmetries in \eqref{energy}. The arithmetic choice of $q$ inside the interval plays no further role.

Elementwise and simultaneous conjugacy also arise in the acceptability
problem for groups \cite{Panja}. For the matrices in the opening example,
put $K=IJ$.

These matrices generate the quaternion subgroup, with $I^2=J^2=K^2=-\id$. The six order-four elements are $\pm I,\pm J,\pm K$. Indeed, an order-four matrix has trace zero by its eigenvalues over $\F_9$, and solving $-a^2-bc=1$ for the entries of a trace-zero matrix gives six choices. Thus the quaternion subgroup is normal. Its conjugations fix the three unsigned axes, and the quotient of order three permutes them cyclically. For example $\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ moves the axis of $I$. All six elements are conjugate, but no conjugation transposes two axes. The quaternion subgroup has an automorphism $I\leftrightarrow J,\ K\mapsto-K$ that fixes its center. Consequently every word on $(I,J)$ is conjugate to the same word on $(J,I)$, although the two ordered pairs belong to different simultaneous orbits. Such pairs occur on two edge-disjoint loops sharing a base vertex by assigning one nonidentity edge per loop.

\section{A local estimate for a pair of samples}
Let $U,V$ be independent with law $\mu_t$. A square is defective if either of its two holonomies differs from $\id$. Keep only the union of defective positions. Take a translated tiling by closed cubes of side $b=8$ with disjoint interiors. A cube is occupied if it contains a defective square strictly in its interior, including all four vertices of that square. There are $m=(N/b)^4$ cubes. We assume throughout that $R_0$ is large enough for the indicated tilings.

\begin{lem}[Chessboard bound]\label{chess}
For any collection $S$ of cubes,
\[
 \Prb(\text{every cube of } S\text{ is occupied})
 \le \bigl(|G|^{8b^4}\ee^{-t\delta}\bigr)^{|S|}.
\]
\end{lem}
\begin{proof}
Cut at two opposite coordinate planes through vertices along cube boundaries. Condition on all edges tangent to and contained in these planes, for both samples. Every plaquette lies in a closed half, and plaquettes common to both halves are fixed. Thus the remaining edge families in the two halves are conditionally independent. Reflection identifies their conditional laws since the fixed edges are pointwise unchanged and \eqref{energy} holds. This assertion uses no positivity of the convolution kernel across a cut through edges.

Write $p(S)$ for the probability in the statement. Duplicate each half of the pattern into the other by reflection to obtain $S^+,S^-$. Conditional independence and Cauchy--Schwarz give
$p(S)^2\le p(S^+)p(S^-)$, with $|S^+|+|S^-|=2|S|$. Maximize $p(S)^{1/|S|}$ over nonempty patterns. If the maximum is positive, each nonempty duplication of a maximizing pattern also attains it, using $p(\varnothing)=1$. Starting from one occupied cube in such a pattern, reflect across a face of a filled rectangular block to double its extent in one direction. The block lies in the copied half whenever its extent is at most half the period. Since $N/b$ is dyadic, successive doublings along the four axes fill the torus. Hence $p(S)\le p(\text{all})^{|S|/m}$.

Strict interiors are disjoint. Full occupation costs at least $m\delta$ in combined energy. The two configurations have $8N^4$ edge values, and the pair of identity configurations contributes one to the denominator. Therefore $p(\text{all})\le |G|^{8N^4}\ee^{-tm\delta}$, as claimed.
\end{proof}

\section{Removing defects at increasing scales}
View edges and squares as geometric cells in the flat torus and use the periodic maximum metric for their centers. Let $\bad_0$ be the set of defective square centers. Put
\[
 s_j=64^{j+1},\qquad k=\max\{j\ge0:s_j\le R/100\}.
\]
Take $R_0$ large enough that $k\ge1$. For levels $0\le j<k$ do the following. Call $x\in\bad_j$ isolated at level $j$ if no point of $\bad_j$ is at distance in $[s_j,12s_j]$ from $x$. Select a maximal subset of the isolated points with pairwise distances at least $s_j$, using a fixed ordering. Two selected points must be more than $12s_j$ apart. For each selected point choose a nearest lattice vertex by a fixed tie rule, and form the closed box of radius $2s_j$ about that vertex. Remove all points at distance less than $s_j$ from any selected point to form $\bad_{j+1}$. The isolation test always uses the whole set $\bad_j$ before the removals at that level.

Each selected box contains exactly the removed centers assigned to it among the current centers, well inside the box. All other current centers are more than $12s_j$ from its representative. Boxes at one level are mutually disjoint. Every isolated point has been removed by maximality. Hence each $x\in\bad_{j+1}$ has a partner in $\bad_j$ at distance between $s_j$ and $12s_j$. This partner may itself have been removed.

\begin{lem}\label{tree}
For every possible square center $x$,
\[
 \Prb(x\in\bad_k)\le \exp(-ct\,2^k)
\]
for $t$ sufficiently large, uniformly in $N,R$.
\end{lem}
\begin{proof}
A point surviving one step has two predecessors, itself and a partner. Iterating produces a binary tree with $2^k$ leaves in $\bad_0$. At a branching on level $j$ the children are at least $s_j$ apart. Each of their subtrees has displacement at most
$12\sum_{i<j}s_i<12s_j/63$. Thus leaves in the two subtrees have separation greater than $(1-24/63)s_j\ge (39/63)64>39$. Applying this to the first branching separating any two leaves proves pairwise separation.

For fixed root the number of embedded trees is at most
\[
 \prod_{j=0}^{k-1}(C_0 s_j^4)^{2^{k-1-j}}
 \le \exp(C_1 2^k).
\]
Indeed the partner has at most $C_0s_j^4$ possible positions, and $\sum_{j\ge0}(j+1)2^{-j}<\infty$.

For a given tree average over the $8^4$ integer translates of the tiling modulo eight. In each direction at least six of the eight offsets place the entire projection of a fixed leaf square strictly inside an interval. Some translate places at least $(6/8)^4 2^k$ leaf squares strictly inside cubes. Their cubes are distinct by separation. Apply Lemma~\ref{chess} to these cubes with that deterministic translate. Summing over trees proves the estimate after increasing $t_0$ to absorb both counting factors.
\end{proof}

Let $\mathcal G$ be the event that $\bad_k$ has no point in the geometric box of radius $2R$ concentric with $D_R$. The number of possible centers there is $O(R^4)$. Since $s_k\le R/100<s_{k+1}$ and $64=2^6$, we obtain
\begin{equation}\label{good}
 \Prb(\mathcal G^c)\le CR^4\exp(-ctR^{1/6}).
\end{equation}
The event and all boxes are functions of the union of defect positions alone.

\section{Local flat extensions and an exchange}
Mark every edge contained in a selected box, including boundary edges. Join two marked edges if they share a plaquette, and take connected components for this adjacency. Edges meeting only at a vertex need not be joined.

\begin{lem}\label{geometry}
After level $j$ each marked component has diameter at most $8s_j$ in the edge-midpoint metric. On $\mathcal G$, every loop of unmarked edges contained in $D_{2R}$ has identity holonomy in each original configuration.
\end{lem}
\begin{proof}
A level-$j$ box has diameter $4s_j$. Two such boxes are separated by more than $8s_j-2$. The level-zero assertion follows since adjacent edge midpoints are at distance at most one. Inductively the old components have diameter at most $8s_j/64=s_j/8$. None can touch two distinct new boxes even allowing one unit of adjacency at either end. Distinct old components have no direct adjacency. Thus a new component involves at most one new box, and its diameter is bounded by
$4s_j+2(1+s_j/8)<8s_j$.

To prove the loop assertion work on temporary copies of $U,V$. Process the selected boxes in increasing order of level. We show by induction that the union of defective centers before level $j$ is exactly $\bad_j$. Every boundary square of a selected box is flat because all current defects inside it lie strictly in the interior, with a margin of at least $s_j-1$ in the center metric. The box embeds without self-identifications since $4s_j<N$. Its boundary is a cubical three-sphere. Its two-skeleton is simply connected, since attaching cells of dimension at least three does not change the fundamental group. Products of boundary edge values therefore depend only on their endpoints. Indeed insertion of a plaquette boundary or cancellation of a backtrack preserves the product. Choosing transports from a root writes the boundary values as $h_x^{-1}h_y$.

Extend these vertex labels arbitrarily into the box and use $h_x^{-1}h_y$ throughout, separately in the two copies. This preserves every boundary edge. Every square incident to a box edge outside the boundary subcomplex lies in the box: in all directions transverse to that edge its coordinates are strictly between the two faces. Thus no exterior square changes. The replacement removes all current defects inside, exactly as required. Boxes at later levels may overlap earlier ones, since the procedure uses the current boundary values.

At the end, both temporary configurations are flat in $D_{2R}$ on $\mathcal G$. This box is contractible and embeds in the torus. All its loop products are then trivial by the same argument. Unmarked edges have kept their original values throughout. The temporary extensions have no role in the probability law.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
On $\mathcal G$ choose deterministic rooted spanning trees of the unmarked subgraph in $D_{2R}$, one per component. In each original field choose the vertex gauge with identity at each root that sets every tree edge to $\id$. Set the gauge to $\id$ on vertices outside this subgraph. By Lemma~\ref{geometry} all unmarked edges in $D_{2R}$ now carry $\id$ in both fields.

Exchange the values in the two gauged configurations on each entire marked component that meets $A$. All affected plaquettes are inside $D_{2R}$ because the component diameters are at most $8s_{k-1}$ and $R+8s_{k-1}+2<2R$. On such a plaquette every marked edge is in the same exchanged component. Its unmarked edges carry $\id$. The two ordered plaquette products are thus exchanged, including for a noncommutative group. Undo the two original gauges separately. Each energy pair is preserved as an unordered pair and the union of defective positions is unchanged.

The unmarked edges return to their original values individually. The unchanged union gives the same marked components and the same trees, so the gauges recomputed from those trees also agree. The map is an involution on $\mathcal G$. Extend it by the identity on $\mathcal G^c$. The resulting bijection preserves the product of the two Gibbs weights and hence the law of the two samples.

Write $(U',V')$ for the image. On $\mathcal G$ we have
\[
   (\pi_A(U'),\pi_B(U'))=(\pi_A(V),\pi_B(U)).
\]
Indeed every edge in $A$ was exchanged or had the common identity value after gauging. Edges of $B$ did not change. The left hand pair has the original joint law, and the right hand pair has the product law. The coupling inequality and \eqref{good} prove the orbit bound.

Finally, the vertex sets of $A$ and $B$ are disjoint. Every pair of local gauges extends simultaneously to a global gauge by setting external values to $\id$. Conditional on any orbit pair of positive probability, the joint edge law is invariant under a transitive product action and hence uniform on the Cartesian product of the orbits. Under the product of the marginal laws the same uniform kernel applies. Summing the absolute differences of masses over the disjoint orbit products gives the equality in \eqref{bound}.
\end{proof}

\section{Finite checks and scope}\label{finite}
Enumerate all determinant-one matrices over $\F_3$ in lexicographic order.
For each pair $(g,h)$ retain the least simultaneous conjugate, and
separately the least representatives of $[g],[h],[gh]$. The latter map
on the 76 orbits has 74 singleton fibers and one fiber of size two.
Its two members are the orbits of $(I,J)$ and $(J,I)$, each of size 12.
The argument in Section~\ref{example} shows that all word classes together
still give exactly 75 records. One can independently check this by generating
the subgroup of $G\times G$ with generators $(I,J)$ and $(J,I)$.
Each of its eight elements has conjugate coordinates.

For a second orbit count, a conjugating element $s$ fixes
$|C_G(s)|^2$ ordered pairs. The centralizer sizes $4,6,24$ occur
with multiplicities $6,16,2$, respectively. Burnside's lemma gives
\[
 \frac{6\cdot4^2+16\cdot6^2+2\cdot24^2}{24}=76.
\]

A direct exchange check uses the torus of side eight. Choose vertices $a=(1,1,1,1)$ and $b=(1,1,5,1)$. At each of these two vertices $v$ assign $g$ to the first positive edge starting at $v$ and $h^{-1}$ to the first positive edge ending there. Use $(I,J)$ at $a$ and $(J,I)$ at $b$ in one sample, and reverse both pairs in the other. All remaining edges start at identity. After independent vertex changes the program aligns the complement of these four edges along a tree and exchanges the two designated edges at $a$. All $24\,576$ unordered pairs of plaquette orders are preserved and a second exchange restores all edge values. With the fixed changes in the script, omitting alignment changes six order pairs. This checks the algebra of the exchange on a prescribed configuration. The large-distance probability estimate rests on Lemma~\ref{tree}.

\smallskip
\noindent The source archive includes the Python programs, instructions and
output log in \texttt{anc/}. A separate check on two directed two-edge
cycles with group $S_3$ sums over all $6^5$ assignments, including one
connecting edge that is then integrated out. For the weight specified
in \texttt{orbits.py}, the 1296 pairs of edge records and the nine pairs
of orbit records give the same total variation distance $11/54$.
This example checks the orbit disintegration in the last step of the proof.

The exponent $1/6$ comes from the chosen scale ratio. Its optimality remains open. The constants require large $t$ relative to $|G|$ and $\delta$. The theorem controls a discrete finite-group law and supplies no continuum limit or continuum spectral gap.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers. He selected the comparison of 576 ordered pairs, 75 word-class records and 76 simultaneous orbits for the opening example and requested a quantitative comparison with the theorem of Adhikari and Cao.

OpenAI's ChatGPT and Codex assisted with the mathematical analysis, proof review, finite computations, comparison with prior work and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.


\begin{thebibliography}{9}
\bibitem{AC} A. Adhikari and S. Cao, \emph{Correlation decay for finite lattice gauge theories at weak coupling}, \href{https://arxiv.org/abs/2202.10375v3}{arXiv:2202.10375v3}.
\bibitem{Biskup} M. Biskup, \emph{Reflection positivity and phase transitions in lattice spin models}, \href{https://arxiv.org/abs/math-ph/0610025}{arXiv:math-ph/0610025}.
\bibitem{Panja} S. Panja, \emph{Acceptability of classical groups in non-zero characteristic}, \href{https://arxiv.org/abs/2303.01133}{arXiv:2303.01133}.
\end{thebibliography}
\end{document}